\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\hypersetup{pdftitle={Local density of sets with unique sums},
 pdfauthor={Obinna Okechukwu},pdfsubject={Additive number theory},
 pdfkeywords={unique sums, disjoint differences, short intervals, binary digits}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\nuTwo}{\nu_2}
\newcommand{\SP}{\mathrm{SP}}
\newcommand{\IN}{\mathrm{IN}}
\newcommand{\lowdens}{\underline d}

\title{Local density of sets with unique sums}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $A$ and $B$ be sets of positive integers for which a sum $a+b$
determines its summands. We construct such a pair with $B=2A$ for which
every interval $(x,(1+c)x]$ contains at least $\eta_c\sqrt x$ elements
of each set, for every fixed $c>0$ and all sufficiently large $x$.
This disproves a 1984 conjecture of Erd\H os and Freud.
For $r$ sets whose counts in $[x,2x)$ have orders $x^{\alpha_i}$
with $\sum_i\alpha_i=1$, we characterize all simultaneous lower bounds
on dyadic cell counts: the normalized demands at each fixed cell length
must have uniformly bounded sum. This gives the sharp gap order
$x^{1-\alpha_i}\log x$ and permits a sumset of lower density arbitrarily
close to one.
Finally, write $\SP=\limsup A(x)B(x)/x$ and
$\IN=\liminf\min\{A(x),B(x)\}/\sqrt x$. We prove
$\IN\le5(2-\SP)^{1/4}$ and show that no larger exponent is possible.
This disproves the conjectural square-root bound in Fang and S\'andor's
Problem~1.5.
\end{abstract}

\noindent\textbf{Keywords.} Disjoint difference sets, unique sums, short intervals.\par
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 11B13; secondary 11B34, 11B05.

\section{Introduction}
A family $A_1,\dots,A_r$ of sets of integers has \emph{unique sums} if
the map $(a_1,\dots,a_r)\mapsto a_1+\cdots+a_r$ is injective on
$A_1\times\cdots\times A_r$. For two nonempty sets this says exactly
that $(A-A)\cap(B-B)=\{0\}$. We write $A(x)=\#\{a\in A:a\le x\}$ for
real $x$. A short interval will usually mean one whose length is a
specified fraction of its left endpoint.

Can $A$ and $B$ both contain on the order of $\sqrt x$ elements up to
$x$? Erd\H os and Freud \cite[pp.~99--100]{EF} answered this earlier
question of Erd\H os and Graham \cite{EG} by assigning the even binary
positions to $A$ and the odd positions to $B$; the same example is
recorded in \cite[p.~389]{EFH}. The digits make the summands
recoverable, but they also leave large gaps. Erd\H os and Freud \cite[p.~109]{EF} showed that if
$\liminf_{x\to\infty}B(x)/\sqrt x>0$, then for each $\varepsilon>0$
one can choose $c>0$ such that for infinitely many $x$,
\[
                   A((1+c)x)-A(x)<\varepsilon\sqrt x
                   \qquad\text{(their (25)).}
\]
Here $c$ may depend on $\varepsilon$. In (26) they proposed a stronger
joint estimate at a fixed relative length: for some fixed $c>0$, along
a sequence $x\to\infty$,
\[
    [A((1+c)x)-A(x)]+[B((1+c)x)-B(x)]=o(\sqrt x).
\]
Theorem~\ref{thm:local} disproves the stronger estimate: both increments
can be bounded below by positive multiples of $\sqrt x$ for every fixed
$c>0$ and all sufficiently large $x$.

\begin{theorem}\label{thm:local}
There is an infinite set $A$ of positive integers such that $A$ and
$B=2A=\{2a:a\in A\}$ have unique sums. For every $c>0$ there are
$\eta_c>0$ and $x_c$ such that for all real $x\ge x_c$,
\[
 \min\{A((1+c)x)-A(x),\, B((1+c)x)-B(x)\}\ge\eta_c\sqrt x.
\]
Moreover $A(x)\asymp B(x)\asymp\sqrt x$.
\end{theorem}

Assigning each binary position to just one summand does more than
give unique sums: if no other bits are constrained, every nonnegative
integer has a representation. Such additive systems were classified by
de Bruijn \cite{deBruijn}; see Nathanson \cite{Nathanson} and, for two
sets, Fang and S\'andor \cite{FSSum}. We instead prescribe local counts.
These constraints change the digits, but the proportion of missing sums
can still be made arbitrarily small.

Our second result characterizes the local demands that a regular family
can meet simultaneously. Demands on cells with the same absolute length
must have a bounded normalized sum across heights; no other restriction
is needed beyond admissibility. This gives the sharp logarithmic factor
in the best possible gap order and permits lower density arbitrarily
close to one. Our third result concerns arbitrary pairs with unique
sums, with no regularity assumption. If the upper limiting product rate
$\SP$ is close to its maximum $2$, then the lower limiting rate $\IN$ of
the smaller count is at most a constant times $(2-\SP)^{1/4}$. The
exponent $1/4$ cannot be increased.

Section~\ref{sec:direct} gives the explicit set and its double and
isolates the uniqueness principle. Sections~\ref{sec:budget}
and \ref{sec:construction} prove the two directions of the criterion;
Section~\ref{sec:consequences} derives the gap and coverage results.
Section~\ref{sec:extreme} proves the sharp fourth-root law.

\section{An explicit set and its double}\label{sec:direct}
The following observation guarantees uniqueness in all our constructions. Write $\nuTwo(z)$ for the largest $v\ge0$ such that $2^v$ divides
a nonzero integer $z$.

\begin{lemma}[The lowest differing bit]\label{lem:valuation}
Suppose $S_1,\ldots,S_r$ are disjoint sets of binary positions and
$\nuTwo(a-a')\in S_i$ whenever $a,a'$ are distinct elements of $A_i$.
For every choice of odd integer coefficients $q_i$, the map
$(a_i)\mapsto\sum_i q_i a_i$ is injective. The valuation hypothesis
holds in particular if $A_i$ consists of nonnegative integers whose
digits outside $S_i$ are determined by strictly lower digits in $S_i$.
\end{lemma}
\begin{proof}
In a nonzero difference of two tuples, the least valuation among the
differing coordinates occurs only once, since the $S_i$ are disjoint.
Multiplication by an odd $q_i$ preserves it. Divide the difference of
the two linear forms by the associated power of two: the resulting
integer is odd and cannot vanish.
For the last assertion, the valuation of a difference equals the first
position at which the two binary expansions disagree, read from the
right. If that position were outside $S_i$, the lower digits in $S_i$
would agree and hence so would the digit in question.
\end{proof}

The even-position example fixes every other bit to zero. The lemma
explains why this is unnecessary: for uniqueness it suffices to protect
the \emph{first differing digit}. This leaves room to put clusters
of elements at prescribed heights. Let
\[
 C=\left\{\sum_{t\ge0}\epsilon_t4^t:
       \epsilon_t\in\{0,1\},\quad\epsilon_t=0\text{ eventually}\right\}.
\]
A nonzero difference of two elements of $C$ has even valuation because
its first unequal base-four digit contributes an odd multiple of a power of four. Multiplication by an odd
number preserves this property. To combine several odd dilates without
losing it, give each dilate a different lowest occupied base-four
position:
\begin{equation}\label{eq:explicit}
               A=\bigcup_{j\ge0}4^j\bigl(1+4(2j+1)C\bigr).
\end{equation}

Within a single piece of \eqref{eq:explicit}, the difference of two
elements is $4^{j+1}(2j+1)(u-v)$ with $u,v\in C$. If the pieces have
indices $j<j'$, their difference divided by $4^j$ is odd. Thus every
nonzero difference of $A$ has even valuation, and those of $2A$ have
odd valuation. Lemma~\ref{lem:valuation} gives uniqueness. The
distribution question is where the clusters in this union fall.

\begin{lemma}[Placing a cluster]\label{lem:cluster}
Fix $0<c\le1$ and set $J=\lceil24/c\rceil$. For every sufficiently
large real $x$, there exist $0\le j\le J$ and a power $H$ of four
with $H>cx/(32\cdot4^{J+1})$ such that
\[
 \{4^j(1+4(2j+1)(H+u)):u\in C,\ 0\le u\le cH/8\}
       \ \subseteq\ A\cap(x,(1+c)x].
\]
\end{lemma}
\begin{proof}
Choose $q$ with $cx/32<4^q\le cx/8$. The odd multiples of $4^q$
are spaced by $2\cdot4^q\le cx/4$, so one satisfies
\[
                  x+cx/4<t4^q\le x+cx/2,\qquad t=2j+1.
\]
Since $t<48/c$, we have $j\le J$. For sufficiently large $x$,
$q\ge J+1$ and $4^J\le cx/4$. Put $H=4^{q-j-1}$; the lower bound
for $4^q$ gives the asserted bound for $H$. If $u$ is as in the
statement, then $u<H$, so $H+u\in C$ without a carry. Its image is
\[
                  t4^q+4^j+4^{j+1}tu.
\]
It lies above $x$. The last two terms are at most $cx/4$ and
$(c/8)t4^q\le 3cx/16$, respectively. Together with the upper
bound for $t4^q$, this places the image below $(1+c)x$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
There are $2^\ell$ elements of $C$ below $4^\ell$. Consequently
$C(y)\ge\sqrt y/2$ for $y\ge1$. The cluster of
Lemma~\ref{lem:cluster} therefore contributes at least
$c\sqrt x/(32\cdot2^{J+1})$ distinct elements for all sufficiently
large $x$. Apply the same lemma at $x/2$ to obtain the claim
for $2A$, with an additional factor $1/\sqrt2$. For $c>1$ use the
subinterval $(x,2x]$. Taking $c=1$ at $x/2$ gives $A(x),B(x)\gg\sqrt x$.
Distinct pairs below $x$ have distinct integer sums in $[0,2x]$;
hence $A(x)B(x)\le2x+1$. Dividing by the lower bound for the other
factor gives both upper bounds.
\end{proof}

The constant obtained here deteriorates exponentially as $c\downarrow0$;
the argument does not give a uniform lower bound in $c$. Thus the
example does not conflict with (25) of \cite{EF}.

\section{A criterion for prescribed local counts}\label{sec:budget}
A relative interval can contain many integers from one set only by
using differences that are not available to the other sets. Which
intervals compete for the same differences? The relevant parameter is
their \emph{absolute length}, not their distance from the origin.

Fix $r\ge2$ and $\alpha_1,\ldots,\alpha_r>0$ with
$\sum_i\alpha_i=1$. We call a family \emph{regular with exponents
$(\alpha_i)$} if, for every $i$,
\begin{equation}\label{eq:reg}
             \#(A_i\cap[x,2x))\asymp x^{\alpha_i}
             \qquad (x\to\infty).
\end{equation}
The constants may depend on the family. For positive integers $n$ and
$1\le k\le n$, split the shell $[2^{n-1},2^n)$ into the cells
\[
 J_{n,k,j}=[j2^{n-k},(j+1)2^{n-k}),\qquad 2^{k-1}\le j<2^k.
\]
Thus fixing the highest $k$ bits, the first of which is one, selects one
cell. Write $M_i(n,k)=\min_j\#(A_i\cap J_{n,k,j})$. Its average-count
scale from \eqref{eq:reg} is $2^{\alpha_i n-k}$, up to a constant.
An \emph{admissible normalized demand array} is a choice of finite
real numbers $u_i(n,k)\ge0$ for
$1\le k\le\lfloor\alpha_i n\rfloor$, nonincreasing in $k$ for each
$i,n$. Extend the array by zero at greater depths.
Call it \emph{attainable} if a regular family of sets of positive
integers with unique sums and a single constant $\kappa>0$ realize
\begin{equation}\label{eq:demand}
 M_i(n,k)\ \ge\ \left\lfloor \kappa\,2^{\alpha_i n-k}u_i(n,k)\right\rfloor
 \qquad(1\le i\le r,\ 1\le k\le\lfloor\alpha_i n\rfloor).
\end{equation}
For fixed $h$, the cells with $k=n-h$ all have length $2^h$.
The \emph{diagonal budget condition} is
\begin{equation}\label{eq:budget}
        B_i:=\sup_{h\in\Z_{\ge0}}\sum_{n>h}u_i(n,n-h)<\infty
        \qquad(1\le i\le r).
\end{equation}

\begin{theorem}[Dyadic demand criterion]\label{thm:budget}
An admissible normalized demand array is attainable if and only if
its diagonal budgets are bounded.
\end{theorem}
Thus \eqref{eq:budget} is necessary for every realizing family, and
when it holds a single family realizes \eqref{eq:demand} simultaneously
at every height and depth.

\subsection{Necessity: counting differences in a fixed interval}
\begin{lemma}\label{lem:short}
If the family is regular with unique sums, then for each $i$ there are
$n_0$ and $K<\infty$ such that for every integer $h\ge0$,
\begin{equation}\label{eq:short}
  \sum_{\substack{n>h\\n\ge n_0}}
     2^{(1-\alpha_i)n-h}M_i(n,n-h)\le K .
\end{equation}
\end{lemma}
\begin{proof}
The signed sum $a_i-\sum_{j\ne i}a_j$ determines the entire tuple:
an equality of such differences becomes an equality of ordinary sums
when one interchanges the other $r-1$ entries between the two tuples.
For each $n\ge n_0$ select the other coordinates independently in
$[2^{n-1}/(r-1),2^n/(r-1))$. Their sum $b$ belongs to
$[2^{n-1},2^n)$, and regularity gives at least a constant times
$2^{(1-\alpha_i)n}$ choices, uniformly in $n$. Pair each with all
$a_i$ lying in the same length-$2^h$ cell as $b$. The resulting
differences are distinct: the signed sum is injective, and the shell
of $b$ distinguishes tuples counted at different $n$. They are all
integers in $(-2^h,2^h)$, so there are fewer than $2^{h+1}$ of them.
Divide by $2^h$.
\end{proof}
Now write $\alpha=\alpha_i$. The restriction $k=n-h\le\alpha n$
gives $h<n\le h/(1-\alpha)$. On this range, insert
\eqref{eq:demand} in \eqref{eq:short}. After weighting, the rounding
error is bounded by $2^{(1-\alpha)n-h}$ per term. The sum of these
errors is at most $(1-2^{-(1-\alpha)})^{-1}$: the final exponent is
nonpositive, and the preceding exponents form an arithmetic progression.
Past this range the demand is zero. The finitely many entries with
$n<n_0$ contribute a bounded amount independently of $h$. Altogether,
\[
 \kappa\sum_{n>h}u_i(n,n-h)
       \le K+O(1)\qquad\text{uniformly in }h.
\]
This is the required diagonal budget.

\section{Constructing sets from the demands}\label{sec:construction}
Suppose \eqref{eq:budget} holds. The construction gives each set its
own free digits, which carry the input and guarantee uniqueness. A
request prescribes a block of high digits. A label and a switch activate
it; lower free digits then supply any bits the block lacks. We first
bound the total request weight through any position, then apply
Lemma~\ref{lem:allocation} to choose labels that prevent conflicting
requests from firing together.

Partition the binary positions
$0,1,\dots$ into infinite sets $S_i$ with
\begin{equation}\label{eq:shares}
          s_i(n):=|S_i\cap[0,n)|=\alpha_i n+O(1).
\end{equation}
For example, assign a position $v$ to the first set when
$\lfloor\alpha_1(v+1)\rfloor>\lfloor\alpha_1 v\rfloor$.
On the remaining positions, in increasing order, use the fraction
$\alpha_2/(1-\alpha_1)$, and continue. The last set receives the
remainder. Each count is the floor of its fraction of the remaining
count, which proves \eqref{eq:shares} by induction.

A member of $A_i$ will carry arbitrary, finitely supported input digits
on its \emph{free} positions $S_i$. Each other digit will be a function
only of strictly lower free digits. By Lemma~\ref{lem:valuation}, every such choice yielding finite
outputs guarantees injectivity, even with odd coefficients. The task
is to use the nonfree digits to meet the local counts.

\subsection{Requests and their cost}
Fix $i$ and suppress its subscript. Choose $R\ge0$ with
$|s(n)-\alpha n|\le R$. Choose an integer $G$ with $\alpha G>2R$;
every $G$ consecutive positions then contain a free position.
Increase $u(n,k)$ by one for $k=1,2$ within the prescribed domain.
The augmented array is still nonincreasing and its diagonal bound
$B$ increases by at most two. This addition will give regularity even
when all the original demands are zero.

With a constant $\kappa>0$ to be chosen, put
\[
  m_{n,k}=\lfloor \kappa\,2^{\alpha n-k}u(n,k)\rfloor,\qquad
  b_{n,k}=m_{n,k}-2m_{n,k+1}.
\]
Use zero entries beyond the prescribed depths. Monotonicity and rounding
give $b_{n,k}\ge0$: for $z=\kappa 2^{\alpha n-k}u(n,k)$,
$2m_{n,k+1}\le2\lfloor z/2\rfloor\le\lfloor z\rfloor$.
Make $b_{n,k}$ separate \emph{requests} at $(n,k)$.
One request must realize one point for \emph{every} word of length $k$
in the top positions below $n$, not only words starting in one.
If requests at a common height give distinct outputs, each depth-$k$
cell will receive at least
$\sum_{l\ge k}2^{l-k}b_{n,l}=m_{n,k}$ points. The factor $2^{l-k}$
counts extensions of its fixed word; the equality telescopes.

A request uses one switch digit, $k$ free digits to supply its top
word, and the first
\[
                         d=s(n)-k-1
\]
free digits for an identifying word. Choose $\kappa$ such that $\kappa 2^R B<1$.
Since $u(n,k)\le B$ and $\alpha n\le s(n)+R$, the quantity before
rounding is at most $\kappa 2^R B\,2^{s(n)-k}<1$ if $s(n)\le k$.
Thus a nonzero request has $s(n)\ge k+1$. In particular $d\ge0$, and at least
one free digit lies below $n-k$. Let $p$ be the highest such position.
The request reserves $[p,n)$ with switch $p$ and has weight $2^{-d}=2^{k+1-s(n)}$, the fraction of free
input strings beginning with its length-$d$ label.

\begin{center}
\begin{tabular}{@{}ll@{}}
\textbf{Symbol} & \textbf{Role in one coordinate}\\
$R,G$ & Discrepancy in the free count; bound on free-digit gaps.\\
$m_{n,k},b_{n,k}$ & Target count; number of requests created at $(n,k)$.\\
$d,p$ & Label length; switch position.\\
$2^{-d}$ & Weight of one request when assigning its label.
\end{tabular}
\end{center}

Fix a position $h$. When $h<n$, a top block $[n-k,n)$ meets $h$
exactly when $k\ge n-h$, or when its cell length $2^{n-k}$ is at most
$2^h$. Thus at each height the telescoping load ends at depth $n-h$.
The same diagonal, of cell length $2^h$, appears in the difference
budget of Lemma~\ref{lem:short}. The weight of the top blocks
through $h$ is
\begin{align}
 \sum_{n>h}2^{1-s(n)}\sum_{k\ge n-h}2^k b_{n,k}
  &=\sum_{n>h}2^{1-s(n)+n-h}m_{n,n-h}
    \notag\\
  &\le 2^{1+R}\kappa\sum_{n>h}u(n,n-h)\le 2^{1+R}\kappa B.\label{eq:load}
\end{align}
Extending the top range to its switch adds at most $G$ positions:
this follows from the bounded free gap if $n-k\ge G$, and directly
from $p\ge0$ otherwise. Every extended interval containing $h$ thus
has an original position in $[h,h+G]$. Given any $0<\eta_0<1/2$, choose
$\kappa$ smaller if necessary so that $(G+1)2^{1+R}\kappa B\le\eta_0$.
The total weight of reserved intervals at any one position is then at
most $\eta_0$.

\subsection{Why checking two endpoints is enough}
We must label the requests so that overlapping reservations cannot both
be used. Two binary words are \emph{incompatible} if neither is a
prefix of the other. The following elementary interval version of
prefix allocation separates the argument about words from the arithmetic
that produced the intervals.

\begin{lemma}[Two-endpoint prefix allocation]\label{lem:allocation}
Let $(I_a,d_a)$ be a well-ordered family of nonempty integer intervals
$I_a=[p_a,n_a)$ and nonnegative integer lengths $d_a$ that are
nondecreasing in this order. Suppose that every earlier interval
meeting $I_a$ contains $p_a$ or $n_a-1$, and that at every position
the sum of $2^{-d_b}$ over the intervals $I_b$ containing that position
is at most $\eta_0<1/2$. There are binary words $w_a$ of lengths $d_a$
such that words assigned to intersecting intervals are incompatible.
\end{lemma}
\begin{proof}
Assign words in the given order. An earlier word of length $d_b\le d_a$
rules out precisely the fraction $2^{-d_b}$ of all length-$d_a$ words
that extend it. To avoid every earlier neighbor of $I_a$, it suffices
to avoid the words at its two endpoints. Their excluded fractions sum
to at most $2\eta_0<1$, even if a neighbor has been counted twice. At
least one word is available. Choosing the first available word in
lexicographic order at each stage gives the assertion by well-founded
recursion.
\end{proof}

Order the requests first by $d$, then by $n$, and break the finitely
many remaining ties arbitrarily. This is a well-order even if one
length occurs at infinitely many heights. Take a new $[p,n)$ and an
earlier $[p',n')$ meeting it. If $n'\ge n$, the earlier interval
contains $n-1$. Otherwise $d'\le d$, and
\[
 n'-k'=n'-s(n')+d'+1\le n-s(n)+d+1=n-k,
\]
since $n-s(n)$ counts nonfree positions. Therefore $p'\le p$ and the
earlier interval contains $p$. The load bound from \eqref{eq:load} and
its extension to the switches verify the other hypothesis of
Lemma~\ref{lem:allocation}, which now assigns a compatible system of labels.

\subsection{Realizing the requested words}
Read the free input from the least significant position upward. A
request is active if its identifying word matches the first $d$ free
bits and its switch bit is one. Every label is read from the same
lowest free positions, so incompatible labels cannot both match a
single input. The allocation lemma therefore makes active
reservations pairwise disjoint. Suppose there are $t$ nonfree positions in the top block
$[n-k,n)$. There are exactly
\[
                   s(n-k)=s(n)-(k-t)=d+1+t
\]
free bits below the block: first the $d$ identifying bits, then $t$
available bits, then the switch. Copy these $t$ available bits, in
order, to the $t$ nonfree positions of the block. Every nonfree
position not assigned by an active request is zero. The rule for a
nonfree position uses only lower free digits, including the switches;
overlapping instructions cannot be active simultaneously.
Figure~\ref{fig:copy} illustrates a request with two copied bits.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.77cm,y=.77cm,every node/.style={font=\small}]
\foreach \x in {0,...,11} {
 \draw[gray!70] (\x,0) rectangle +(1,.65);
 \node[font=\scriptsize,anchor=north] at (\x+.5,-.08) {\x};}
\foreach \x/\lab in {0/w,2/\xi,4/\zeta,6/1,8/a,9/\xi,10/b,11/\zeta}
 \node at (\x+.5,.33) {$\lab$};
\draw[thick] (8,-.03) rectangle (12,.68);
\draw[->] (2.5,.7) to[out=55,in=125] (9.5,.7);
\draw[->,dashed] (4.5,.7) to[out=56,in=125] (11.5,.7);
\node[anchor=north,align=center,font=\footnotesize] at (.5,-.48) {label};
\node[anchor=north,align=center,font=\footnotesize] at (6.5,-.48) {switch};
\node[anchor=north,font=\footnotesize] at (10,-.48) {prescribed block};
\end{tikzpicture}
\caption{One request with $n=12$, $k=4$, and the even positions free.
The label $w$ and the switch select the request. The four top bits,
read in increasing order, can be any $(a,\xi,b,\zeta)$: the free inputs
at positions 2 and 4 supply the two nonfree entries. Blank cells
are not specified by this request.}\label{fig:copy}
\end{figure}

An input of finite support gives an integer, since each active request
requires a distinct switch with value one. Take $A_i$ to consist of all
positive outputs. To realize a chosen top word, match its request's
label, turn on the switch, and set its $t$ copied bits and the $k-t$
free bits in the top block as prescribed; set all other free bits to
zero. No active reservation writes at or above $n$: one meeting that
range either overlaps the chosen request or has a switch at least $n$.
The output is therefore less than $2^n$, and is positive because its
switch is on. Requests ending at the same $n$ have incompatible labels
since their intervals contain $n-1$. Their outputs differ on the free
bits. The telescoping count now proves \eqref{eq:demand}.

Finally, at most $2^{s(n)}$ outputs are less than $2^n$, because all
free bits from $n$ on must be zero. For $2^{n-1}\le x<2^n$, the interval
$[x,2x)$ contains either $[3\cdot2^{n-2},2^n)$ or
$[2^n,3\cdot2^{n-1})$, according as $x\le3\cdot2^{n-2}$ or not.
The augmented depth-two demands give $\gg x^\alpha$ points in the
contained cell for all large $n$. This and the preceding upper bound
prove \eqref{eq:reg}. Since there are only finitely many coordinates,
$\kappa$ can be chosen small enough for all of them. This completes the
proof of Theorem~\ref{thm:budget}.

\section{Relative intervals, largest gaps, and coverage}\label{sec:consequences}
Two choices of the demands illustrate what the criterion measures.
If a depth is kept fixed while the height increases, the same demands
are repeated at many different absolute lengths. If the depth may grow
with the height, it is possible instead to put one point in every
sufficiently short cell. The cost in the latter case is a logarithm,
and it is unavoidable.

\begin{corollary}\label{cor:sum}
Let $f(1)\ge f(2)\ge\cdots>0$. The choice $u_i(n,k)=f(k)$ on the
prescribed domains is attainable if and only if $\sum_{k\ge1}f(k)<\infty$.
In that case the family can be chosen so that for each $c>0$, each $i$,
and all sufficiently large real $x$,
\[
                      \#(A_i\cap(x,(1+c)x])\gg_{c,f} x^{\alpha_i}.
\]
Here and below constants may also depend on the fixed exponents and $r$.
\end{corollary}
\begin{proof}
Substitute $n=h+k$ in \eqref{eq:budget}. The resulting sum is precisely
$\sum_{1\le k\le\alpha_i h/(1-\alpha_i)} f(k)$, and its upper index
tends to infinity with $h$. For the interval assertion assume $0<c\le1/2$.
There is at most one power of two in the interior of $(x,(1+c)x]$, so some
part lying in a single shell has length at least $cx/2$. The upper
endpoint of that shell is at most $3x$. Fix $k$ with $2^k>12/c$.
Every depth-$k$ cell in the shell has length less than $cx/4$, so the
chosen part contains one whole cell, even if its left endpoint is
excluded. Its shell index $n$ tends to infinity with $x$, and eventually
$k\le\alpha_i n$. Now apply \eqref{eq:demand}; the positive quantity
before taking the floor is a constant times $x^{\alpha_i}$ or larger.
For $c>1/2$ use the interval for $c=1/2$.
\end{proof}

\begin{corollary}\label{cor:gaps}
A regular family with unique sums can simultaneously satisfy, for
the increasing enumeration $a_{i,1}<a_{i,2}<\cdots$ of each set,
\begin{equation}\label{eq:gap}
     a_{i,j+1}-a_{i,j}=O\big(a_{i,j}^{1-\alpha_i}\log a_{i,j}\big).
\end{equation}
Conversely, for any regular family with unique sums, and for every
$i$, the left side is not $o(a_{i,j}^{1-\alpha_i}\log a_{i,j})$.
\end{corollary}
\begin{proof}
Take $u_i(n,k)=1/n$. At length $2^h$ the corresponding sum is
\[
                 \sum_{h<n\le h/(1-\alpha_i)}\frac1n=O_{\alpha_i}(1)
                 \qquad(h\ge1).
\]
Write $\alpha=\alpha_i$. Choose an integer $L$ for which $c2^L\ge1$
in \eqref{eq:demand}. At depth $k=\lfloor\alpha n-\log_2 n\rfloor-L$,
every cell in every sufficiently large shell contains a point. Its
length is at most $2^{L+1}n2^{(1-\alpha)n}$. A gap inside one shell
spans at most two cell lengths. A gap across shells spans at most the
last cell of one and the first cell of the next: a whole intermediate
shell cannot be empty. This gives \eqref{eq:gap}.

For the converse suppose the little-$o$ estimate held for one $i$.
For every $\varepsilon>0$, all gaps meeting a sufficiently high
$n$th shell then have length at most
$g_n=\varepsilon n2^{(1-\alpha)n}$. Indeed the left endpoint is below
$2^n$, the function $x^{1-\alpha}\log x$ is eventually increasing,
and each of the finitely many early gaps eventually misses the shell.
Each cell of length $2^h$ in the shell contains at least $2^h/g_n-1$
points: the points split the cell into subintervals of length at most
$g_n$. Insert this estimate in Lemma~\ref{lem:short}, keeping
$h<n\le h/(1-\alpha)$. It gives
\[
 K\ \ge\ \frac{1}{\varepsilon}
          \sum_{h<n\le h/(1-\alpha)}\frac1n
       -\sum_{h<n\le h/(1-\alpha)}2^{(1-\alpha)n-h}.
\]
The second sum is bounded independently of $h$ and $\varepsilon$.
The first harmonic sum, without its prefactor, tends to
$\log(1/(1-\alpha))>0$. Taking $h\to\infty$ and then
$\varepsilon\downarrow0$ is impossible.
\end{proof}

For $T\subseteq\Z_{\ge0}$ write
$\lowdens(T)=\liminf_{X\to\infty}|T\cap[0,X)|/X$.

\begin{corollary}\label{cor:coverage}
Under \eqref{eq:budget}, for every $\varepsilon>0$ there is a family
as in Theorem~\ref{thm:budget} for which
\[
                 \lowdens(A_1+\cdots+A_r)\ge1-\varepsilon .
\]
For the same family every map $(a_1,\ldots,a_r)\mapsto\sum_i q_i a_i$
with odd integer coefficients $q_i$ is injective. The demand constant
$\kappa$ may depend on $\varepsilon$.
\end{corollary}
\begin{proof}
The odd-coefficient assertion follows directly from
Lemma~\ref{lem:valuation} for the free sets used in the construction.
For coverage choose the load bound $\eta_0$ there as small as desired.
Given $2^{N-1}<X\le2^N$, split the $N$ bits of each input
$v\in[0,2^N)\cap\Z$ among the free sets $S_i$. Before any nonfree
digits are filled, these $r$ inputs sum to $v$. Discard inputs for which
some coordinate has no free one: their proportion is at most
$\sum_i2^{-s_i(N)}=o(1)$.

Fix $L$ and take $N\ge L$. Discard also any input whose activated
reservations meet the top $L$ positions $[N-L,N)$. A switch at or
above $N$ cannot be active. For each reservation with switch $p<N$,
all $d$ label digits are below $p$, so exactly a $2^{-d}$ fraction of
the $2^N$ inputs match its label. By the load bound and a union bound
over $r$ coordinates and $L$ positions, this second discard costs at
most a fraction $rL\eta_0$. No remaining active reservation can write
beyond the top of the input: it would have to start below $N$ and
contain $N-1$. Thus each coordinate gains less than $2^{N-L}$ from
the inserted digits. Inputs $v<X-r2^{N-L}$ that survive consequently give
distinct sums below $X$; the free digits recover the input tuple, and
the sum map is injective. As $2^N/X<2$, the upper limiting missing
proportion is at most $2r(2^{-L}+L\eta_0)$. First take $L$ large, then
$\eta_0$ small.
\end{proof}

\begin{corollary}\label{cor:double}
For every $\varepsilon>0$ a single set $A$ and its double $2A$ can
simultaneously have unique sums, satisfy the interval bounds of
Theorem~\ref{thm:local}, satisfy \eqref{eq:gap} with exponent $1/2$,
and have $\lowdens(A+2A)\ge1-\varepsilon$.
\end{corollary}
\begin{proof}
Use the even free positions for $A$ and take $u(n,k)=k^{-2}+n^{-1}$.
The two summands pass the diagonal test by the proofs of
Corollaries~\ref{cor:sum} and \ref{cor:gaps}. Use the same output
rule shifted left one bit for the odd free positions, fixing position
zero to zero. This gives exactly $2A$, not a separately chosen second
set. Its intervals, labels, and switches are translates of those for
$A$, so the load estimate is unchanged. The coverage proof applies to
these two complementary sets of free positions. The local counts and
gaps transfer to $2A$ by dilation.
\end{proof}

\section{The sharp exponent for the product of the counts}\label{sec:extreme}
Let $A,B\subseteq\Z_{\ge0}$ be infinite with unique sums. To compare
with Erd\H os--Freud and Fang--S\'andor we use their notation
\[
 \SP=\limsup_{N\to\infty}\frac{A(N)B(N)}N,\qquad
 \IN=\liminf_{N\to\infty}\frac{\min\{A(N),B(N)\}}{\sqrt N};
\]
it makes no difference whether $N$ ranges over the integers or the
positive reals. Distinct sums give $A(N)B(N)\le 2N+1$, so $\SP\le2$.
If $\SP$ is close to two, for some large $N$ the pairs in $[0,N]^2$
must represent nearly every integer in $[0,2N]$. What does this force
at smaller heights? Erd\H os and Freud's examples
\cite[proof of Theorem~3, part~3.3, p.~105]{EF} have $\SP=2(k+1)/(k+2)$ and
$\IN=1/\sqrt{k}$ for $k\ge2$. This suggests a square-root law.
Fang and S\'andor \cite[Corollary~1.4 and Problem~1.5]{FS} proved
$\IN\le2\sqrt[3]{3}(2-\SP)^{1/6}$ and asked whether exponent
$1/2$ is possible. The answer lies between these exponents.

\begin{theorem}[Sharp fourth-root law]\label{thm:fourth}
For every pair of infinite sets of nonnegative integers with unique sums,
\[
                         \IN\le 5(2-\SP)^{1/4}.
\]
The exponent is optimal: for every $\beta>1/4$ there is no absolute
constant $C$ for which $\IN\le C(2-\SP)^\beta$ holds for all such pairs.
\end{theorem}

If either set is finite then $\IN=0$, so the inequality also holds
in that case. Unlike the criterion in Theorem~\ref{thm:budget}, it
requires no density hypothesis on either summand.

\subsection{Pairs crossing a threshold}
Fix an integer $N$ and put $P(t)=A(t)B(t)$ and
$D=2N+1-P(N)$. Thus $D$ counts missing integers in $[0,2N]$ when
both summands are at most $N$.

\begin{lemma}[Corner and crossing bounds]\label{lem:corners}
For every integer $0\le t<N/2$,
\begin{equation}\label{eq:corner}
                            t+1-D\le P(t)\le t+D.
\end{equation}
With $s=\lfloor N/4\rfloor$, every integer $0<y<s$ satisfies
\begin{equation}\label{eq:cross}
       y\big(A(s)-A(y)\big)\big(B(s)-B(y)\big)\le4sD.
\end{equation}
\end{lemma}
\begin{proof}
The two ends $[0,t]$ and $[2N-t,2N]$ each contain at least $t+1-D$
represented integers. The first group comes from the lower corner
$[0,t]^2$; the second comes from the opposite corner $[N-t,N]^2$.
The corners do not intersect, but their \emph{differences} $a-b$ all
belong to $[-t,t]$. Differences, like sums, are injective on $A\times B$.
So all $P(t)$ pairs in the lower square and at least $t+1-D$ in the
upper square compete for only $2t+1$ differences. The upper bound
in \eqref{eq:corner} follows, and the lower-left corner alone gives the
lower bound.
Figure~\ref{fig:corners} shows the two competing sets of pairs.
Comparing the upper bound with the number of sums represented in $[0,t]$,
at most $2D$ pairs satisfy $\max(a,b)\le t<a+b$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.97cm,y=.91cm,every node/.style={font=\small}]
\draw[->] (-.12,0) -- (4.38,0) node[right] {$a$};
\draw[->] (0,-.12) -- (0,4.32) node[above] {$b$};
\draw[gray!65] (0,0) rectangle (4,4);
\fill[black!20] (0,0) -- (1.1,0) -- (0,1.1) -- cycle;
\fill[black!20] (4,4) -- (4,2.9) -- (2.9,4) -- cycle;
\draw[thick] (0,0) rectangle (1.1,1.1);
\draw[thick] (2.9,2.9) rectangle (4,4);
\draw (0,1.1) -- (1.1,0) (2.9,4) -- (4,2.9);
\draw[dashed] (0,.45) -- (3.55,4);
\node[font=\footnotesize] at (2.65,1.35) {$a-b=\text{constant}$};
\draw[->,gray!80] (2.42,1.53) -- (1.58,2.03);
\node[below] at (0,0) {$0$}; \node[below] at (1.1,0) {$t$};
\node[below] at (2.9,0) {$N-t$}; \node[below] at (4,0) {$N$};
\node[left] at (0,1.1) {$t$}; \node[left] at (0,2.9) {$N-t$};
\node[left] at (0,4) {$N$};
\end{tikzpicture}
\caption{Shaded triangles account for the extreme low and high sums.
Both corner squares use the same difference interval $[-t,t]$.
A diagonal of fixed difference can contain at most one pair, even
when it meets both squares.}\label{fig:corners}
\end{figure}

Why sum over thresholds? A pair appears for exactly $\min(a,b)$
consecutive values of $t$: from $\max(a,b)$ through $a+b-1$. Taking
$s=\lfloor N/4\rfloor$, summing the last bound over $0\le t<2s$
therefore gives
\[
       \sum_{\substack{a\in A,\ b\in B\\a,b\le s}}\min(a,b)\le4sD.
\]
Each pair with both coordinates in $(y,s]$ contributes at least $y$.
This proves \eqref{eq:cross}.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:fourth}]
Put $\delta=2-\SP$. Choose integers $N\to\infty$ for which
$P(N)/N\to\SP$. Along this sequence $D/N\to\delta$.
Counting sums gives $\IN\le\sqrt2$. If $\delta\ge1/128$, then
$5\delta^{1/4}\ge5\cdot128^{-1/4}>\sqrt2$, so this already suffices.
Otherwise apply Lemma~\ref{lem:corners} and set
$d=D+\lceil\sqrt N\rceil$ and $y=32d$. Eventually
$0<y<s$: the strict inequality uses $32\delta<1/4$. Also $y\to\infty$
even when $\delta=0$. By \eqref{eq:cross}, the product of the two
increments is at most $s/8$. But $P(s)\ge s+1-D>31s/32$ eventually,
by \eqref{eq:corner} and $D/s\to4\delta<1/32$.
If both $A(y)<A(s)/2$ and $B(y)<B(s)/2$, the increments have product
greater than $P(s)/4>s/8$. Thus one of the two counts is already at
least half its later value. If $A(y)\ge A(s)/2$, then
$A(s)B(y)\le2P(y)\le2(y+D)\le66d$; otherwise the same holds after
interchanging $A$ and $B$. In either case, writing
$F(t)=\min\{A(t),B(t)\}$ gives $F(s)F(y)\le66d$. Both $s$ and $y$
go to infinity, so
\[
 \IN^2\le\liminf_{N}\frac{F(s)F(y)}{\sqrt{sy}}
       \le 66\sqrt{\delta/8}\le25\sqrt\delta .
\]
Here $s/N\to1/4$ and $y=32d$; the calculation also yields zero when
$\delta=0$. Taking square roots proves the claim.
\end{proof}

\subsection{Alternating digit blocks}
The upper bound needs counts on two different scales, $s$ and $y$.
To see why it cannot have a larger exponent, make the digit counts
oscillate between two imbalances, while keeping every digit available
in exactly one summand.

\begin{proof}[Proof of optimality in Theorem~\ref{thm:fourth}]
For an integer $m\ge1$ assign the lowest $m$ positions to $A$. Then
assign blocks of $2m$ positions alternately to $B$, $A$, $B$, and so on.
Each set consists of all nonnegative integers supported on its
positions and zero outside them. Their sums are unique by
Lemma~\ref{lem:valuation}. Among the first $n$ positions the two
numbers of assigned positions differ by at most $m$: after the initial
block the difference oscillates between $m$ and $-m$. For
$2^n\le x<2^{n+1}$, each counting function is at least $2^{(n-m)/2}$.
Thus
\begin{equation}\label{eq:blockmin}
                               \IN\ge 2^{-(m+1)/2}.
\end{equation}
Stop just after a $B$-block, at $n=(4j+3)m$, $j\ge0$. All available
$A$-bits below $n$ lie in $[0,n-2m)$, and the next bit, at $n$, is
again an $A$-bit. Take $N=2^n+2^{n-2m}$. Every choice of low $B$-bits
fits below $N$; every choice of low $A$-bits fits both with and without
the extra bit at $n$. Hence $P(N)\ge 2\cdot2^n$. Letting $j\to\infty$
with $m$ fixed gives
\[
                    \SP\ge\frac{2}{1+2^{-2m}},\qquad
                    2-\SP\le 2^{1-2m}.
\]
An estimate with exponent $\beta>1/4$ and constant $C$ would now force
$2^{-(m+1)/2}\le C2^{\beta(1-2m)}$ for every $m$, contradicting
$2\beta>1/2$.
\end{proof}

The optimal exponent does not determine the best constant. The local
criterion also leaves a different endpoint question: when can prescribed
demands coexist with a sumset of lower density exactly one, rather than
arbitrarily close to one in a family depending on the error tolerance?


\begin{thebibliography}{9}
\bibitem{deBruijn} N.~G.~de Bruijn, On number systems,
\emph{Nieuw Arch. Wisk.} (3) \textbf{4} (1956), 15--17.
\bibitem{EF} P.~Erd\H os and R.~Freud, On disjoint sets of differences,
\emph{J. Number Theory} \textbf{18} (1984), 99--109.
\href{https://doi.org/10.1016/0022-314X(84)90046-5}{doi:10.1016/0022-314X(84)90046-5}.
\bibitem{EFH} P.~Erd\H os, R.~Freud and N.~Hegyv\'ari,
Some results in combinatorial number theory, in \emph{Topics in Classical
Number Theory} (Budapest, 1981), Colloq. Math. Soc. J\'anos Bolyai,
vol.~34, North-Holland, Amsterdam, 1984, 389--396.
\bibitem{EG} P.~Erd\H os and R.~L.~Graham, \emph{Old and New Problems and
Results in Combinatorial Number Theory}, Monographies de L'Enseignement
Math\'ematique, vol.~28, Geneva, 1980.
\bibitem{FS} J.-H.~Fang and C.~S\'andor, On disjoint sets,
\href{https://arxiv.org/abs/2208.11357v1}{arXiv:2208.11357v1} (2022).
\bibitem{FSSum} J.-H.~Fang and C.~S\'andor, On sets with sum and difference
structure, \emph{Int. J. Number Theory} \textbf{21} (2025), 2185--2193.
\href{https://doi.org/10.1142/S1793042125501064}{doi:10.1142/S1793042125501064}.
\bibitem{Nathanson} M.~B.~Nathanson, Additive systems and a theorem of
de Bruijn, \emph{Amer. Math. Monthly} \textbf{121} (2014), 5--17.
\href{https://arxiv.org/abs/1301.6208}{arXiv:1301.6208}.
\end{thebibliography}
\end{document}